\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[One long side]{One long side and the path property\\ for maximum hulls of polygon animals}
\begin{abstract}
We prove that for odd $k\ge1025$, every animal of regular
$k$-gons maximizing convex hull area has a path as its graph
of shared whole sides, for every number of cells. For $n\ge17$
the end centres span a hull side of length at least
$0.35(n-1)$ in units of the centre spacing. Every other side
has length at most $0.106(n-1)$. The proof penalizes high
multiplicity in a diagram of tree cuts, estimates the
contribution at a single gap by a signed area form, and
compares a leaf away from the long side with an extension
at its endpoint.
\end{abstract}
\maketitle

\section{Statement}
Let an animal consist of $n$ congruent regular polygons with
disjoint interiors and connected graph of shared whole sides.
The objective is the area of the convex hull of their union
\cite[II.9]{K}. Take apothem $1/2$. Put $N=n-1$.
\begin{theorem}\label{main}
For every odd $k\ge1025$ and every $n\ge2$, each maximizing
animal of regular $k$-gons has a path as its graph of
whole-side adjacencies. If $N\ge16$, the segment between
its end centres is a side of the centre hull of length
at least $0.35N$. All its other sides have length at most
$0.106N$.
\end{theorem}
For $n\le16$ this follows from \cite{Linear} and its
separation estimate, with the two-cell case immediate.
Assume $N\ge16$ below. The assertion holds uniformly
even when there are many more steps than directions.
It does not say that all centres lie on the hull or
give the value for all $n$. Earlier results give exact
optimization for $k\ge64n$ in \cite{Linear} and for
$n\ge(100k)^{120}+1$ in \cite{Large}.

\section{A perimeter and area budget}
Write $A$ for twice the centre hull area, $p$ for its
perimeter and $J=A+p$. Put
\[
 t=\pi/k<0.00307,\qquad F_l=\tfrac l2\cot(\pi/(2l))
                    \quad(l\ge1).
\]
We use $l^2/\pi-0.28\le F_l\le l^2/\pi$ for $l\ge2$,
as in \cite{Linear}. Twice the cell hull area lies between
$J+\pi/2$ and $J+\pi/2+\eta$ for
$\eta=(1.02n+1.6)t^2$, by the disk comparison there,
which uses only $t\le1/60$ and $p\le2N$.

We need a trial chain allowing turns of both signs.
Take the directions $i\pi/n$, $1\le i\le N$, rounding
each to the nearest multiple of $t$ with index congruent
to $i-1$ modulo two. The errors are at most $t$, and all
directions stay in $[0,\pi]$ since a point outside at
distance at least $t$ from that interval cannot be nearest.
The alternating parity fits the cells. Every subchain
of length $l\ge2$ has displacement at least
$l(2/\pi-t)>\sec t$ by summing the unrounded geometric
progression and bounding the error by $lt$. This ensures
separation of nonconsecutive cells. The chain is simple
by height monotonicity, since horizontal steps at the same
height cannot reverse (the unrounded directions increase
in increments at most $\pi/17$ and two consecutive steps
cannot both have the same horizontal direction).

For a split into prefix and suffix of lengths $l,N-l$,
the determinant of their displacements before rounding
is at least
\[
            (2/\pi)^2 l(N-l)\sin(N\pi/(2n)).
\]
Indeed the two ideal average directions differ by
$N\pi/(2n)$. Rounding changes this by at most
$2t l(N-l)$. Thus all intermediate centres are strictly
on one side of the closing chord. The signed doubled
area of the chain closed by its chord is a lower bound
for $A$. The perimeter of the convex hull need not include
all steps. We account for this explicitly.

\begin{lemma}\label{perim}
For the rounded chain the perimeter is at least the
closing length plus $N\cos t$.
\end{lemma}
\begin{proof}
Let $P_i$ be the successive centres and $u_i$ the unit
vectors in the ideal directions, $1\le i\le N$.
Give the closing chord its actual unit direction $u_{N+1}$.
The directions are cyclically ordered, since the closing
direction lies strictly between $\pi$ and $2\pi$. For
each $i$ integrate the hull support function between the
right normals of $u_i$ and $u_{i+1}$, using the vertex
$P_i$ to bound it below (cyclic indices, $P_{N+1}=P_0$).
The integral of the unit normal on this interval is
$u_i-u_{i+1}$. Hence by the perimeter formula the sum
is at least
$\sum_i u_i\cdot(P_i-P_{i-1})$, which proves the assertion.
\end{proof}

Append angle $\pi$ to the rounded list. Its determinants
against the steps give a projection at most the closing
length. The signed sum of pair determinants before rounding
is $F_n$ with zero gradient, so Taylor comparison costs at
most $n^2t^2$ as in \cite{Linear}. At a maximizing animal
the disk comparison now gives
\begin{equation}\label{budget}
 E=N+F_n-J\le n^2t^2+Nt^2/2+\eta
             \le3n^2t^2\le0.000029n^2 .
\end{equation}
Since $p\le2N$, this implies $A\ge0.294N^2$ for $N\ge16$.

\section{The degree of a gap}
Take any spanning tree on the centres. It is plane since
each edge passes through the midpoint of a shared side.
Use the gaps of \cite{Even,Linear}, namely the directed
sides of the centre hull in counterclockwise order. Each
gap vector $g_i$ is a sum along the tree path joining its
ends. Each edge occurs either nowhere or in two opposite
orientations. Represent the latter by a chord joining
the two gap indices. As in \cite{Even}, the boundary
intervals of the two parts of a tree cut cannot alternate
by planar separation, and nesting of cuts gives noncrossing
chords. We have
\[
       A=\sum_{i<j}\det(g_i,g_j),\qquad p=\sum_i |g_i|.
\]
Let $d_i$ be chord degree counting multiplicity and $d$
its maximum. Let $m$ be the maximum multiplicity of one
pair of indices.

\begin{lemma}\label{degree}
One has $A\le\sum_{i:d_i>0} F_{d_i}\le2dN/\pi$
and $d\ge0.45N$.
\end{lemma}
\begin{proof}
Expand the determinant sum in chord pairs. Disjoint
and coincident chords have zero interaction. Two chords
meeting at $i$ contribute the determinant of their vectors
at $i$ in the cyclic order of their other endpoints starting
after $i$. This follows by putting $i$ first in the sum,
whose value is invariant under cyclic shift by closure.
For a group with identical other endpoint replace each
vector at $i$ by their average, of norm at most one.
This preserves every cross-group total and makes within-group
determinants zero. The contribution is now a signed sum
on $d_i$ vectors of length at most one. Its maximum is
attained for unit vectors by separate linearity, so is
at most $F_{d_i}$ by the Hermitian calculation in
\cite{Linear}. Sum using $\sum d_i\le2N$ and the area
lower bound.
\end{proof}

\section{A penalty for multiplicity}
\begin{lemma}\label{mult}
One has $E\ge0.04m(m^2-1)/n$ and $m\le0.106N$.
\end{lemma}
\begin{proof}
Select a pair of multiplicity $m$. Give each chord its
initial weight one and add $0.04w(w^2-1)/n$ to $J$, where
$w$ is the total weight on this selected pair. Concentrate
between disjoint or coincident chords as in \cite{Even}.
The determinant term is affine in each transfer, perimeter
is convex and so is the added term on $w\ge0$. Thus some
endpoint does not decrease the augmented score. The final
diagram is a simple star or a triangle with integer
weights of total $l\le N$.

In a star, expand the weights as unit copies in the
noncentral gaps and append one direction supplying the
central length. The determinant sum on these $l+1$ lines,
taken in absolute value term by term, plus $l$, bounds
the original unaugmented score of that star.
If $w\ge2$, there is a run of at least $w$ identical
lines after sorting modulo $\pi$. By the line deficit
lemma in \cite[Section 2]{Many}, the loss from $F_{l+1}$
is at least
\[
      \frac{l+1}{6}\cdot
         \frac{\pi^2 w(w^2-1)}{12(l+1)^2}.
\]
Indeed the offsets from equal spacing in this run are
an arithmetic progression, and their squared deviations
are smallest about their own mean. This pays the penalty,
also trivial for $w\le1$.

For a triangle with $w\le0.8N$ use the three-arm estimate
of \cite{Even}. The augmented score is at most
\[
 0.28868N^2+1.7321N+0.04(0.8N)^3/(N+1)
                  \le N+0.318(N+1)^2-0.28 .
\]
For $w>0.8N$, bound pair determinants directly and
perimeter by $2N$. The result is at most
\[
 w(N-w)+(N-w)^2/4+2N+0.04N^2
                  \le N+0.318(N+1)^2-0.28 .
\]
Both comparisons hold for $N\ge16$. Thus the original
augmented score was at most $N+F_n$. For $m\ge2$ use
$m^2-1\ge3m^2/4$ and \eqref{budget} to get
$m<0.099n\le0.106N$. For $m=1$ the bound is immediate.
\end{proof}

\section{Only a short remainder}
Choose a gap of degree $d$. Put $r=N-d$, including in
the remainder the edges not represented in the diagram.
The $d$ incident chords alone have score at most
$d+F_{d+1}$ by the star estimate. The remaining chords
alone contribute at most $r^2/\pi$ to doubled area.
Indeed concentrate with only the determinant term as
objective. In a star use the signed sum bound on the
noncentral increments alone, and in a triangle use
$r^2/(2\sqrt3)$ by \cite{Even}. The perimeter contribution
is at most $2r$. A remaining chord interacts with at most
$2m$ of the selected chords, since they can meet only
at its two endpoints. Thus
\[
 J\le d+F_{d+1}+r^2/\pi+2r+2mr .
\]
Using the bounds on $F$ gives
\[
 E\ge0.318(2dr+2r)-0.28-r-2mr .
\]
For $r\ge1$ Lemmas~\ref{degree} and \ref{mult} make this
at least $0.033Nr$. Thus $r\le0.002N$ by \eqref{budget},
also valid if $r=0$.

Let $L$ be the length of the chosen side. The remaining
sides have total length at most $d+2r=N+r$ by path lengths.
Each individually has length at most $m+r$. By the
isoperimetric inequality
\[
       (L+1.002N)^2\ge p^2\ge2\pi A\ge 2\pi(0.294N^2).
\]
In particular $L\ge0.35N$.

\section{Exchanging a leaf}
Suppose $r>0$. The path between the endpoints of the
chosen side omits a leaf of the tree. Delete its cell.
The doubled centre area decreases by at most $2(m+r)$.
Indeed a nonextreme centre costs nothing. At an extreme
centre $x$ with neighbouring extremes $a,b$, join the
neighbours to the parent $y$ of $x$. The area lost is
bounded by the sum of the two triangles with common base
$xy$, since the remaining hull contains $a,b,y$. Equivalently
the lost region lies in the fan from $y$ to the two incident
sides, by convexity. The doubled areas are at most
$|a-x|+|b-x|$ since $|x-y|=1$. Neither side is the chosen
one. Perimeter falls by at most two by the triangle
inequality, or by integrating the increase of support
on adjoining $x$ to a hull containing $y$.

Attach one cell at a chosen side endpoint, along a cell
normal within $t$ of its outward direction perpendicular
to the long side. This is possible without overlap.
For every other retained centre at distance $D\ge1$
from this endpoint the squared distance to the new centre
is at least
\[
                1+D^2-2D\sin t>1.01>\sec^2t,
\]
since all retained centres are in the inner half-plane.
The new cell shares a side with the chosen endpoint.
The doubled centre area increases by at least $L\cos t$
by the exterior triangle on the long side. Perimeter
cannot decrease. Since $1\le r\le0.002N$, we have
\[
     2(m+r)+2+\eta\le2(m+r)+2+0.001N<0.99L .
\]
Even allowing the entire disk comparison error the
cell hull has improved. This contradiction proves $r=0$.

The chosen path therefore contains every tree edge,
and every other hull side has length at most $m$.
Any edge of the adjacency graph outside the path would
have to join its endpoints. Otherwise one can extend a
three-edge star to a spanning tree, whereas the proof
works for every spanning tree. The endpoints are at distance
at least $0.35N>1$. This finishes Theorem~\ref{main}.

The Lean file \texttt{Item21LongSide.lean} verifies the
numerical degree, triangle, multiplicity, remainder, base
and extension estimates. The diagram argument, perimeter
comparison and geometry remain written proofs.

\end{document}